\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=23.5mm,bottom=24.5mm,headheight=15pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,xcolor,fancyhdr}
\usepackage[hypertexnames=false,bookmarksnumbered=true]{hyperref}
\definecolor{accent}{HTML}{135D64}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={Yangcheng Li},
 pdftitle={Realizing Derived Algebras by Smooth Joint Images at Optimal Test Size},
 pdfsubject={Realization by polynomial observations over a field of characteristic zero},
 pdfkeywords={cotangent complex, homotopy colimit, Maurer-Cartan, unipotent group}}
\newcommand{\runningtitle}{Derived Realization and Optimal Test Size}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,topsep=4pt,itemsep=3pt,parsep=0pt}
\newtheorem*{mainC}{Theorem C}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathcal C}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Sp}{\operatorname{Spec}}
\newcommand{\h}{\mathfrak h}
\newcommand{\g}{\mathfrak g}
\newcommand{\gr}{\operatorname{gr}}

\newcommand{\CE}{\operatorname{CE}}
\newcommand{\MC}{\operatorname{MC}}
\newcommand{\TW}{\operatorname{TW}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Nat}{\operatorname{Nat}}
\newcommand{\ad}{\operatorname{ad}}

\newcommand{\ot}{\otimes^{\mathbf L}}
\newcommand{\LL}{\mathbb L}
\newcommand{\holim}{\operatorname*{holim}}
\newcommand{\hocolim}{\operatorname*{hocolim}}

\newcommand{\PU}{\mathcal P}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.12em #1}}
\begin{document}
\title{Realizing Derived Algebras by Smooth Joint Images\\ at Optimal Test Size}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
We study the homotopy colimit of the coordinate rings of the joint
images of a finite list of observations. Even when each maximal
test recovers the source, the derived fiber can have a nonzero
minimal differential. Over a field of characteristic zero we
characterize all fibers of smooth split realizations at rational
points. A connected augmented connective commutative algebra occurs
exactly when the homology of its cotangent fiber has finite total
dimension. For a nontrivial target let $m$ be the highest degree
of this homology. The minimum test size is $m+1$ and the minimum
number of observation blocks is $m+2$. We attain both bounds with
coset maps from one unipotent group. All joint images are affine
spaces, and the homotopy colimit splits as the tensor product of the
source ring and the target. At the minimum block count, at most one
facet of the simplex boundary can be missing. We also construct
targets of arbitrarily large differential word length for which
quadratic observations are necessary and sufficient on affine space.
\end{abstract}


\section{An inverse problem for joint images}\label{intro}

Record a parameter $t$ three times and test all pairs. Each pair
already gives the whole line. Its ring is $K[t]$, as is the ring
of each single observation. The ordinary colimit is still $K[t]$.
The homotopy colimit has an extra exterior generator in homological
degree one. Indeed the diagram is constant on the face poset of a
triangle boundary. The free commutative algebra functor preserves
homotopy colimits, and the chains on that boundary have one class
in each of degrees zero and one.

A differential creates a different problem. For example, compare
\begin{equation}\label{toy}
 D_\lambda=(\Lambda_K(a,b,z),d),\qquad
 |a|=|b|=1,\quad |z|=3,\quad da=db=0,\quad dz=\lambda ab .
\end{equation}
The cotangent fibers agree for $\lambda=0,1$, but the class of $ab$
survives only for $\lambda=0$. Can smooth joint images produce
the differential as well as the three generators? We answer this
question for arbitrary connected targets, including ones in which a
differential depends on generators that are themselves not closed.

\subsection{Observations and the algebra they define}
Throughout, $K$ is a field of characteristic zero. We model connective
commutative derived $K$-algebras by graded-commutative differential
graded (DG) algebras in nonnegative homological degrees, with
quasi-isomorphisms inverted. Equivalently, degree $i$ is cochain
degree $-i$. Products of graded objects use the Koszul sign rule.
Mapping spaces are derived. We write $\ot$ for derived tensor
products and omit the superscript over a field.

An observation system on $X=\Sp B$ consists of $b\ge1$ nonempty
finite lists of functions in $B$, called \emph{blocks}, indexed by
a set $U$.
\begin{itemize}
\item For $J\subseteq U$, let $B_J\subseteq B$ be generated over
$K$ by all functions in the blocks in $J$. Then $X_J=\Sp B_J$
is the scheme-theoretic image of the corresponding joint map to a
product of affine spaces. In particular $B_\varnothing=K$.
We say that $J$ \emph{recovers the source} if $B_J=B$.
\item A design $\Delta$ is a simplicial complex on $U$ containing
every singleton. Its nonempty faces are the tests. The test size
$k=\max_{J\in\Delta}|J|$ counts blocks, regardless of the number of
functions in each block.
\item The inclusions $B_I\subseteq B_J$ for $I\subseteq J$ give
a diagram on the face poset. Its \emph{coherent algebra} and
comparison map are
\begin{equation}\label{glue}
   \C_\Delta=\hocolim_{J\in\Delta\setminus\{\varnothing\}}B_J,
   \qquad \epsilon:\C_\Delta\longrightarrow B .
\end{equation}
The homotopy colimit is in commutative derived $K$-algebras. Degree
zero gives the ordinary colimit. Including the empty face has no
effect, since the diagram is then the left Kan extension with
initial value $K$.
\end{itemize}

In a \emph{smooth split realization}, $X$ and every tested $X_J$
are smooth affine schemes of finite type over $K$, $H_0(\epsilon)$
is an isomorphism, and we choose a section $s:B\to\C_\Delta$ of
$\epsilon$ in derived algebras and a point $x:B\to K$. The target is
the augmented algebra
\begin{equation}\label{fiber}
                  D\simeq\C_\Delta\ot_{B,s}K,
\end{equation}
with augmentation induced by $\epsilon$. It is connected, meaning
that $H_0(D)\to K$ is an isomorphism. We write
\[
                  Q(D)=K\ot_D\LL_{D/K}
\]
for the cotangent complex at this augmentation. Recovery by a maximal
test supplies a section, via $B_J=B\to\C_\Delta$. The definition
above allows a section without requiring such a test.

\subsection{Classification and simultaneous minima}

\begin{mainA}[Realization]\label{a}
For a connected augmented connective commutative derived $K$-algebra
$D$, the following are equivalent.
\begin{enumerate}
\item $D$ admits a finite smooth split realization.
\item $\sum_i\dim_K H_i Q(D)<\infty$.
\item $D$ admits a model $(\Sym_K V,d)$ on finitely many generators
of strictly positive homological degrees with $dV\subseteq(V)^2$.
\end{enumerate}
Here $\Sym$ denotes the free graded-commutative algebra.
For $D\not\simeq K$ satisfying these conditions, put
$m=\max\{i:H_i Q(D)\ne0\}$. The two minima are attained together,
\begin{equation}\label{counts}
                 k_{\min}=m+1,\qquad b_{\min}=m+2 .
\end{equation}
On $m+2$ blocks take all proper subsets. There are polynomial
observations on an affine space with coordinate ring $B$ such that
\begin{equation}\label{split}
         \C_\Delta\simeq B\otimes_K D
                   \quad\text{under and over }B .
\end{equation}
All joint images are affine spaces. Each inclusion $B_I\subseteq B_J$
is a polynomial extension. Every sublist of at least $m$ blocks
recovers $X$ by itself. In fixed affine coordinates the observation polynomials
can be taken of degree at most $\lfloor(m+1)/2\rfloor$.
For $D\simeq K$ one identity observation suffices.
\end{mainA}

In \eqref{split} the structure maps on the right are inclusion of $B$
and the augmentation of $D$. Thus every rational point of this source
gives the same fiber. Recovery from $m$ blocks concerns a single
joint image. The minimum $m+1$ concerns the diagram needed for the
prescribed fiber. The integer $m$ measures the degrees of minimal
generators. For instance a free algebra on a degree-two generator has
$m=2$ although its homology is unbounded.

\begin{mainB}[Design at the minimum block count]
Suppose $D\not\simeq K$ is realized with $b=m+2$ blocks and put
$n=m+1$. At most one of the $n$-element faces can be absent.
If the missing face is $U\setminus\{v\}$, then
\begin{equation}\label{kernelmain}
 H_m Q(D)\cong
 \bigcap_{i\ne v}\ker\big(T^*_{x_v}X_{\{v\}}\to
                              T^*_{x_{vi}}X_{\{v,i\}}\big),
\end{equation}
where $x_v$ and $x_{vi}$ are the respective images of $x$. Thus injectivity of the maps from
the single-block cotangent spaces to $T_x^*X$ forces the entire boundary.
For integral $X$, omission is impossible when $m=1$ and requires
$\dim H_{m-1}Q(D)\ge\dim H_m Q(D)$ when $m\ge2$. For each $m\ge2$
a smooth affine line realizes equality with one face absent.
\end{mainB}

Theorem~B concerns alternative designs for a target. The boundary
always works by Theorem~A. We do not optimize the dimension of the
source or of individual blocks.

\begin{mainC}[Optimal polynomial degree for a family]
For every $r\ge3$ there is a finite minimal model $A_r$ whose first
nonzero differential has word length $r$ and which is not a homotopy
retract of any positive two-stage semifree algebra. Among realizations
on affine spaces the minimum of the largest degree among the observation
polynomials is two. It is attained together with
$k=2r+2$ and $b=2r+3$.
\end{mainC}

Here polynomial degree is measured in a single system of affine
coordinates on the source, common to all blocks. Word
length counts factors in the free graded-commutative algebra of a
minimal model. Section~\ref{length} gives the precise definition.

\subsection{What the construction adds}
The observation diagram and its cotangent calculation were studied
in \cite{Li}, including the realization of complexes by linear data
and bounds in terms of vertex links. A complex of vector spaces
cannot distinguish the algebras in \eqref{toy}. Here the input is
an algebra together with its multiplication and differential, and
the output is an equivalence of augmented algebras. We recall the
cotangent calculation to prove the lower bounds and use an explicit
top-degree formula to analyze missing tests.

Finite limits of smooth objects also enter the universal property
of derived manifolds \cite{CS}. In our algebraic problem the rings
must be the actual subalgebras generated by sublists of one list
of functions. Both the shape of this diagram and the number of
blocks are constrained. In another direction, Berest, Ramadoss and
Yeung \cite[Theorem~1.1]{BRY} identify representation homology of
pointed simply connected spaces of finite rational type with
Lie algebra cohomology for current Lie algebras. Here the coefficient subalgebra varies with the face.

The proof has three steps. First we replace the target by a bounded
DG Lie algebra, using Lie bar--cobar duality \cite{LV}. Second we
put ordinary Lie subalgebras on a simplex and take coset observations
of a single unipotent group. This uses the idea of cosimplicial
denormalization \cite[Definition~4.21]{Pridham}. Third we recover
the DG Lie algebra by compatible polynomial forms and identify the
result on all connective test algebras. The general descent principle
for Maurer--Cartan spaces is established in \cite{Bandiera}.
We give a direct comparison to keep track of the two maps in
\eqref{split} and of the particular finite diagram. The last section
uses a Lie algebra splitting and retractions to produce the quadratic
coordinates in Theorem~C.

\section{Cotangent bounds and the shape of an optimal design}\label{bounds}

\subsection{The generator space and the lower bounds}
We use the model structure with quasi-isomorphisms as weak
equivalences and surjections in positive homological degrees as
fibrations \cite[Section~2, p.~3]{MM}. A positive semifree algebra here is free
as a graded-commutative algebra on positive-degree generators with
differential in earlier generators. Such algebras are cofibrant.
A model is minimal if the differential has zero linear part.

\begin{lemma}\label{minimal}
Every connected augmented $D$ has a minimal model $(\Sym V,d)$,
possibly on infinitely many generators. For this model
$H_iQ(D)\cong V_i$.
\end{lemma}
\begin{proof}
Choose a DG algebra representing $D$. Starting at $K$, extend a map
to this representative in increasing degrees. Before adjoining
generators of degree $i$, the map induces isomorphisms below $i-1$
and a surjection in degree $i-1$. Represent a basis of its kernel
on $H_{i-1}$ by cycles. Adjoin generators with these differentials
and map them to elements bounding the images of the cycles. Next
adjoin closed degree-$i$ generators mapping to cycles representing a
basis complementary to the image on $H_i$.

At $i=1$ there is no kernel to kill. At any step a cycle of degree
$i$ has zero linear part in the first family just added, since
the prescribed boundaries were independent in the old homology.
If the cycle represents a class in the next kernel, it also has
zero linear part in the second family, by the choice of complement.
Thus every differential can be chosen decomposable. Later steps
preserve the isomorphisms already obtained, so the union is a
semifree resolution. The module of differentials of a semifree
resolution computes the cotangent complex. Its fiber at the
augmentation has underlying space $V$ and differential the linear
part of $d$, which vanishes.
\end{proof}

For a point $x$ in a smooth split system write
$V_J=T^*_{x_J}X_J$ and $V_X=T_x^*X$. We use an explicit chain
model for the following formula, also used in \cite[Section~6]{Li}.
\begin{proposition}\label{flags}
There is an equivalence of complexes
\begin{equation}\label{flagformula}
  V_X\oplus Q(D)\simeq
  \hocolim_{J\ne\varnothing} V_J \simeq F_\bullet(V),
  \qquad
  F_a(V)=\bigoplus_{J_0\subsetneq\cdots\subsetneq J_a}V_{J_0},
\end{equation}
where the flags are of nonempty tested faces. The differential
deletes each face with alternating sign, applying the structure map
to the coefficient when deleting $J_0$.
\end{proposition}
\begin{proof}
At the given point, derived maps into a split square-zero extension
$K\oplus M$ over $K$ compute derivations. Applying \eqref{glue} to
these mapping spaces expresses derivations of $\C_\Delta$ as a
homotopy limit of local derivations. The representing cotangent fiber
is therefore the homotopy colimit of the local cotangent fibers
\cite[Section~7.3]{HA}, which are $V_J$ in degree zero by smoothness.
The normalized simplicial replacement gives the flag complex
\cite{Dugger}. In the transitivity triangle for $K\to B\xrightarrow{s}
\C_\Delta$, the first map on fibers is split by $\epsilon$.
The relative term is $Q(D)$ by base change along $x$, proving
\eqref{flagformula}.
\end{proof}

This proves the equivalence of (ii) and (iii) in Theorem~A and
the implication from (i). Indeed $F_\bullet$ is finite-dimensional
and concentrated in degrees $0,\ldots,k-1$. Hence $k\ge m+1$.
A test using all blocks would be terminal in the nonempty face poset,
making $\C_\Delta$ discrete and $\epsilon$ an equivalence. Thus
$b\ge k+1$ for a nontrivial target.

\subsection{The last differential of the flag complex}

\begin{lemma}\label{top}
Let $|U|=n+1$, $n\ge2$, and let $\Delta$ contain no full test.
Call a vertex $i$ complete if all $n$-element subsets containing
$i$ are faces. For any covariant diagram $V$ of vector spaces on
the nonempty faces, $H_{n-1}F_\bullet(V)$ is isomorphic, after
ordering $U$, to the space of tuples $(a_i\in V_{\{i\}})_{i\in U}$
such that
\begin{enumerate}
\item $a_i=0$ unless $i$ is complete,
\item $a_i,a_j$ have equal images in $V_{\{i,j\}}$ on every edge.
\end{enumerate}
\end{lemma}
\begin{proof}
A top flag consists of the first $1,2,\ldots,n$ entries of a
permutation $(i_1,\ldots,i_{n+1})$, viewed as subsets. Multiply its
coefficient by the sign of the permutation. Assign zero to flags
whose last face is absent. Deleting the prefix of size $j$ for
$2\le j\le n$ equates the signed coefficients before and after
interchanging entries $j,j+1$. Indeed the shorter flag has just
these two possible completions, with opposite permutation signs.
If only one completion exists its coefficient must vanish. If
neither exists the equality holds by the zero convention.

The signed coefficient therefore depends only on $i_1$, giving
$a_{i_1}$, and vanishes if any required last face is absent.
Deletion of the singleton gives precisely the edge condition.
An edge in no top flag imposes nothing further since both of its
endpoints then have zero coefficient. Conversely these conditions
give a cycle by reversing the rule. There is no term in degree $n$.
\end{proof}

\begin{proof}[Proof of Theorem B]
The lower bounds force $k=n$. A missing $n$-face makes every one
of its vertices incomplete, so two missing faces would leave no
complete vertex. This contradicts $H_{n-1}Q(D)\ne0$. If the only
missing face is $U\setminus\{v\}$, all edges from $v$ occur, and
Lemma~\ref{top} gives \eqref{kernelmain}. Each map to the cotangent
space of the source factors through the corresponding edge.

Assume $X$ integral and write $\eta$ for its generic point.
The tested images are integral and the maps to them are dominant. At the generic point their cotangent maps into
the source are injective after extending scalars, by separability in
characteristic zero. With one face missing the top homology
therefore vanishes generically. Pulling the cotangent bundles back
to $X$ makes the flag differentials maps of vector bundles.
Write $h_a(y)$ for the dimension of the flag homology over
$\kappa(y)$, and $r_a(y)$ for the rank of its differential out of
degree $a$, with $r_0=0$. We have $h_m(\eta)=0$. There is no term
above degree $m$, so $r_m(\eta)-r_m(x)=h_m(x)$. Consequently
\begin{equation}\label{specialize}
  h_{m-1}(x)=h_{m-1}(\eta)+h_m(x)+r_{m-1}(\eta)-r_{m-1}(x).
\end{equation}
The last difference is nonnegative by specialization. In degree
zero the flag homology is $\Omega^1_{B/K}\otimes_B\kappa(y)$ at
every $y$. Indeed derivations out of the ordinary colimit $B$ are
compatible families of derivations out of the $B_J$. Thus $h_0$
is constant by smoothness, ruling out $m=1$. For $m\ge2$ apply
\eqref{flagformula} at $x$ to get the claimed inequality.

For sharpness take $n\ge3$ and the cone from $v$ over the boundary
on the other $n$ vertices. On $\A^1$ observe $t^2$ at $v$ and $t$
elsewhere, as in the ramified example of \cite[Section~6]{Li}.
All images are smooth. The other vertices are joined by edges, so the
ordinary colimit identifies all copies of $t$ and assigns $t^2$ to
the apex. Any leaf gives a section.

At zero the diagram of cotangent spaces splits into the line
supported only at $\{v\}$ and a constant line on faces meeting the
leaves, extended by zero. The first summand has flag complex the
suspension of the augmented chains of the link of $v$ after
barycentric subdivision. The second has the chains of the poset of
faces meeting the leaves. Deleting $v$ retracts this poset onto the
nonempty faces of the leaf boundary, with the composite inclusion
below the identity. The link and the leaf boundary are both
$(n-2)$-spheres. Thus $Q(D)$ has one class in each of degrees
$n-2,n-1$ and no others. A decomposable in these generators
has degree at least $2(n-2)>n-2$, so both differentials vanish.
This realizes equality at both minima.
\end{proof}

\begin{example}[Why integrality matters]\label{disconnected}
For every $n\ge2$ keep the same cone but use the disconnected
smooth source
\[
 X=\mathbb G_m\sqcup\Sp K,\qquad B=K[t,t^{-1}]\times K.
\]
Observe $(t,0)$ at $v$ and both $(t,0),(t^{-1},0)$ at each leaf.
Their product $(1,0)$ separates the components. Thus the apex ring
is $K[t]$ and every face meeting a leaf has ring $B$. Multiplication
$B\otimes_{K[t]}B\to B$ is an isomorphism. The mixed summands
vanish because $t$ acts invertibly on one component and as zero on
the other. Hence any two maps from $B$ agreeing on $K[t]$ coincide.
The ordinary colimit is $B$ even for $n=2$, and a leaf supplies a
section.

At the isolated point the only nonzero coefficient in the flag
diagram is the line at $v$. Its link is an $(n-2)$-sphere, so
$Q(D)$ is a single line in degree $m=n-1$. This gives a missing
facet for $m=1$ and violates the adjacent-degree inequality for
every $m\ge2$. The general kernel formula still holds.
\end{example}

\section{A bounded Lie model}\label{strict}

We now prove sufficiency in Theorem~A. Put $n=m+1$, so $n\ge2$.
Use cochain degrees on Lie algebras. For a DG Lie algebra $L$ in
degrees $\ge2$, finite in each degree, write $\CE(L)$ for the
commutative Chevalley--Eilenberg coordinate algebra, with
$(L^p)^\vee$ in homological degree $p-1$. The sign convention is
that the universal degree-one element $\xi$ of $L\otimes\CE(L)$
satisfies $d\xi+\frac12[\xi,\xi]=0$, reading the coordinates in
nonpositive cochain degrees. Equivalently the differential is dual,
with suspension signs, to the internal differential and the bracket.
For unbounded $L$ this identity is read component by component.
The differential on each coordinate uses only generators of smaller
homological degree, so the algebra is semifree.

\begin{lemma}\label{strictify}
If $D$ has a finite minimal model $(\Sym V,d)$ with highest
generator degree $m$, there is a finite-dimensional nilpotent
DG Lie algebra $L$ concentrated in degrees $2,\ldots,n$ such that
\[
          \CE(L)\simeq D,\qquad H^p(L)\cong(V_{p-1})^\vee .
\]
For a purely quadratic differential one may take the internal
differential of $L$ to be zero.
\end{lemma}
\begin{proof}
Write $A=(\Sym V,d)$ and form the coaugmented cochain coalgebra
$C^i=(A_i)^\vee$. Positivity gives finite dimension degreewise
and conilpotence, since iterating the reduced coproduct splits a
positive degree into strictly positive parts. Use the Lie cobar
construction $P$ on $C$. As a graded Lie algebra it is free on
the reduced coalgebra shifted up one degree. The differential
has contributions from the differential and reduced coproduct
of $C$. Here the cobar construction uses the reduced coalgebra,
and the Chevalley--Eilenberg coalgebra below includes the ground
field. Thus $P^{<2}=0$ and each $P^p$ is finite-dimensional.

By Lie bar--cobar duality \cite[Corollary~11.3.8 and
Section~11.3.11]{LV} the unit from $C$ to the Chevalley--Eilenberg
coalgebra of $P$ is a quasi-isomorphism. Dualizing in each degree
gives $\CE(P)\xrightarrow{\sim} A$. Positivity makes every word
length finite in a fixed degree, so dualization introduces no
power-series completion. Taking the cotangent fiber and retaining
the linear differential in $\CE(P)$ gives
\[
                H^p(P)^\vee\cong H_{p-1}Q(D)\cong V_{p-1}.
\]
In particular $H^{>n}(P)=0$.

Choose a complement $W$ of $Z^n(P)$ in $P^n$. Then
$I=W\oplus P^{>n}$ is a DG Lie ideal by positivity. It is acyclic
because $d|_W$ is injective, $dW=dP^n$ and the higher cohomology
vanishes. The quotient $L=P/I$ is finite and nilpotent by degree.
The map $\CE(L)\to\CE(P)$ is a quasi-isomorphism by the decreasing
word-length filtration. On the associated graded it is a symmetric
algebra map induced by a quasi-isomorphism of complexes, and the
filtration is finite in each degree. For a purely quadratic $d$,
the shifted dual gives the bracket directly, with $d^2=0$ giving
the graded Jacobi identity.
\end{proof}

Keeping the upper degree $n$ in this step matters. In the construction
below the number of vertices is exactly one more than this upper
degree.

\section{Joint images of coset observations}\label{geometry}
\subsection{Ordinary Lie algebras on the faces of one simplex}

Let $U=\{0,\ldots,n\}$. For $S\subseteq U$ set
\[
 E_S=\Lambda_K(e_i:i\in S),\qquad |e_i|=-1,\qquad \partial e_i=1 .
\]
The degree convention here and through Section~\ref{assemble} is
cohomological. Use the tensor differential $D_E$ on $E_S\otimes L$
and the scalar-extension bracket
\[
 [a\otimes x,b\otimes y]=(-1)^{|x||b|}ab\otimes[x,y].
\]
Define ordinary Lie algebras
\begin{equation}\label{hs}
          \h_S=Z^0(E_S\otimes L)\subseteq\g=\h_U .
\end{equation}
For $S\ne\varnothing$ multiplication by any $e_i$ with $i\in S$
contracts $E_S\otimes L$. Taking cycles in \eqref{hs} retains the
subspaces that would disappear on taking cohomology.

Filter $\h_S$ decreasingly by requiring Lie degree at least $p$
in $L$, and denote the filtration by $F^p$. It satisfies
$[F^p,F^q]\subseteq F^{p+q}$. Put
$W_S=\ker(K^S\xrightarrow{\sum}K)$, using the same letters $e_i$
for coordinate vectors.
\begin{lemma}\label{graded}
Inside $\g$, the intersection of $\h_S$ and $\h_T$ is $\h_{S\cap T}$.
This identity persists on the associated graded, where
\begin{equation}\label{gradedformula}
      \gr_F^p\h_S\cong\bigwedge^p W_S\otimes L^p,\qquad 2\le p\le n .
\end{equation}
In particular $\h_S=0$ for $|S|\le2$.
\end{lemma}
\begin{proof}
In a cycle the term of smallest Lie degree $p$ is killed by
contraction with the sum functional. Splitting off one $e_i$ shows
that the contraction kernel is $\bigwedge^p W_S\otimes L^p$.
Conversely any such term $a$ is the leading component of the cycle
$D_E(e_i a)=a-e_iD_Ea$, since $D_Ea$ has Lie degree $p+1$ if
nonzero. This proves the natural identification for nonempty faces.
For the empty face both sides vanish. Exterior monomials supported
in both $S$ and $T$ are supported in $S\cap T$. Intersecting with
the total cycle kernel, or just the contraction kernel in a graded
piece, proves both intersection statements.
\end{proof}

\subsection{One affine source and all its images}
Use the finite Baker--Campbell--Hausdorff law to form the split
unipotent groups $G=\exp\g$ and $H_S=\exp\h_S$. In exponential
coordinates they are affine spaces with polynomial multiplication
and inversion. The filtration gives a central series with additive
vector group quotients. Our source is $X=G$. The $i$th observation
is the map to the space of left cosets
\begin{equation}\label{observations}
 q_i:G\longrightarrow G/H_{U\setminus\{i\}},\qquad
                      g\longmapsto gH_{U\setminus\{i\}} .
\end{equation}
We use cosets $gH$ throughout. No subgroup needs to be normal.

\begin{proposition}\label{actual}
For every $J\subseteq U$, the actual joint image is $G/H_{U\setminus J}$,
embedded as a closed subscheme in the product of the individual
blocks. Each projection of joint images is a coordinate projection
in polynomial coordinates chosen for that arrow. For $|J|\ge n-1$
the joint image is a copy of $G$.
\end{proposition}
\begin{proof}
For a filtered Lie subalgebra $\h\subseteq\g$ choose a vector space
complement $M$ splitting every filtration step. The map
\[
   M\times\h\longrightarrow G,\qquad (x,y)\longmapsto\exp(x)\exp(y)
\]
is a polynomial isomorphism. In filtration degree $p$ its logarithm
is $x_p+y_p$ plus a polynomial in terms of smaller filtration
indices, since each nonlinear term is an iterated bracket. Recover
$x_p,y_p$ recursively by subtraction and projection. Right
multiplication by $\exp\h$ is free and transitive on the second
factor at fixed $x$, so $M$ represents the quotient, with a
polynomial section. For nested subalgebras split first by the
larger one and then inside it by the smaller one. This proves
the assertion about the quotient projections.

Put $S=U\setminus J$, $S_i=U\setminus\{i\}$. The joint map factors
through $G/H_S$. With the lower filtration coordinates fixed, the
output of index $p$ in the product is affine linear in the input
of index $p$, with linear part
\[
       \gr^p\g/\gr^p\h_S\longrightarrow
                    \bigoplus_{i\in J}\gr^p\g/\gr^p\h_{S_i}.
\]
This map is injective by Lemma~\ref{graded}. The remaining terms
in that component depend only on lower filtration indices.
Choose linear left inverses and solve for the coordinates of
$G/H_S$ in increasing order. This produces a polynomial left
inverse defined on the ambient product. The induced ring map is
therefore surjective. Since $G\to G/H_S$ has a section, this
closed subscheme is exactly the scheme-theoretic image. The empty
list gives a point. When $|J|\ge n-1$, Lemma~\ref{graded} gives
$H_S=1$.
\end{proof}

\begin{corollary}\label{dimensions}
Writing $\ell_p=\dim L^p$, the dimensions of the source and an
individual block in \eqref{observations} are
\begin{equation}\label{dims}
       \dim X=\sum_{p=2}^n\binom np\ell_p,\qquad
       \dim X_{\{i\}}=\sum_{p=2}^n\binom{n-1}{p-1}\ell_p .
\end{equation}
The observation polynomials have degree at most $\lfloor n/2\rfloor$
in linear exponential coordinates on $\g$ and linear complement
coordinates on the blocks.
\end{corollary}
\begin{proof}
Subtract the dimensions in \eqref{gradedformula} for $U$ and $S_i$.
For the degree bound assign a coordinate from filtration index $j$
weight $j$. An iterated bracket contributing to the output of
index $p$ has total input weight at most $p$. The recursive inverses
in Proposition~\ref{actual} preserve this bound by substitution.
Here all input weights are at least two and all output weights
are at most $n$. The same argument works for any positive bracket
filtration, choosing compatible complements for each subgroup.
\end{proof}

For example, suppose all generators are odd and the differential
is purely quadratic. If $d_j$ counts the generators of degree
$2j-1$ and $d_r$ is the last nonzero count, Lemma~\ref{strictify}
gives $\ell_{2j}=d_j$ and $\ell_{2j+1}=0$. Thus tests of size $2r$
on $2r+1$ blocks suffice over $K$, with source dimension
$\sum_{j=1}^r\binom{2r}{2j}d_j$. Both counts are optimal by Theorem~A.

\begin{example}[A quadratic observation]\label{examplequadratic}
For \eqref{toy}, take $L^2=K^2$, $L^4=K$ with zero differential
and bracket dual to $dz$. Thus $n=4$. Put $W=W_U$ and write
$\g=V\oplus Z$ with $V=\bigwedge^2 W\otimes K^2$ and
$Z=\bigwedge^4 W$. The bracket on $V$ takes values in the central
line $Z$ and is the wedge product times the alternating pairing on
$K^2$. In the convention of Section~\ref{strict}, this pairing takes
the value $-\lambda$ on the ordered basis dual to $a,b$.
Each $\h_{S_i}$ is a six-dimensional subspace $V_i$ of $V$
with zero bracket. Write $v=m_i+u_i$ with $u_i\in V_i$ and $m_i$
in a fixed complement. The block is explicitly
\[
          (v,z)\longmapsto
           \big(m_i,\ z-\tfrac12[m_i,u_i]\big).
\]
Indeed multiplying this representative by $(u_i,0)$ restores
$(v,z)$. Both targets use five blocks of dimension seven on
$\A^{13}$. At $\lambda=0$ the central correction vanishes.
\end{example}

\section{Recovering the differential and bracket}\label{forms}

The subgroups in Section~\ref{geometry} are indexed by the
\emph{complement} of the observed blocks. Reversing the indexing
order in this way puts the inclusions of their Lie algebras in the
direction needed for compatible forms. The following comparison
recovers the original Lie differential before we take any
Maurer--Cartan spaces.

Let $\PU$ be the poset of all nonempty subsets of $U$ ordered by
inclusion, including $U$ itself. For $S\in\PU$ write
\[
 \Omega(S)=K[t_i,dt_i:i\in S]\big/
                    \big(\textstyle\sum t_i-1,\sum dt_i\big)
\]
for graded-commutative polynomial forms on the simplex $\Delta^S$,
with $|t_i|=0$, $|dt_i|=1$. Restriction to $T\subseteq S$ sets
the absent coordinates and their differentials to zero. For a
covariant diagram $M$ of vector spaces with maps $\iota_{TS}$ put
\[
 \TW(M)=
 \left\{(\eta_S)\in\prod_{S\in\PU}\Omega(S)\otimes M_S:
     \eta_S|_T=(1\otimes\iota_{TS})\eta_T
                  \text{ for }\varnothing\ne T\subseteq S\right\}.
\]
These compatible forms constitute the Thom--Whitney complex for the
face diagram. For Lie algebras it has the pointwise bracket.

\subsection{Integration on faces}
\begin{lemma}\label{integration}
The functor $\TW$ is exact on vector space diagrams. Integration is
a natural quasi-isomorphism to the complex
\begin{equation}\label{simplicial}
 C^a(M)=\bigoplus_{|S|=a+1} M_S,\qquad
 (\delta u)_S=\sum_{j=0}^{a+1}(-1)^j
      \iota_{S\setminus\{i_j\},S}\,u_{S\setminus\{i_j\}},
\end{equation}
where the second formula uses $S=\{i_0<\cdots<i_{a+1}\}$.
\end{lemma}
\begin{proof}
Polynomial forms extend from a simplex boundary
\cite[Section~10]{FHT}. One direct construction corrects the
facets one at a time. Pull back the error on the facet $t_i=0$
by $t_j\mapsto t_j/(1-t_i)$ for $j\ne i$, and multiply by a
sufficiently high power of $1-t_i$. The result is polynomial,
agrees with the error on that facet and vanishes on corrected
facets by compatibility. Taking one extra power ensures vanishing
at the opposite vertex as well. To lift a compatible family through
an objectwise surjection, proceed by increasing dimension. At each
face correct an arbitrary lift by extending the boundary error
with coefficients in the kernel. This gives exactness.

Integration is defined over $\mathbb Q$ by the polynomial simplex
formula and extended to $K$. Stokes' identity makes it a cochain
map. Filter by successive skeleta. At each step the new kernel is
a sum of forms relative to a simplex boundary tensored with $M_S$.
Integration on relative forms induces an isomorphism with $K$
in the dimension of the simplex and the other cohomology vanishes.
Indeed ordinary simplex forms contract to constants by polynomial
homotopy to a vertex. Boundary extension and the long exact
sequence then give the relative assertion by induction on dimension,
starting at a point and using the same skeleton argument on the
boundary. This proves the comparison.
\end{proof}

\subsection{A strict comparison map}

\begin{theorem}\label{compare}
With $F^pL=L^{\ge p}$ there is a filtered DG Lie map
$\Phi:L\to\TW(\h)$ inducing a quasi-isomorphism on every
filtration step.
\end{theorem}
\begin{proof}
Order the tensor factors as $\Omega(S)\otimes E_S\otimes L$. Put
\[
       r_S=\sum_{i\in S}t_i e_i,\qquad
       w_S=d_\Omega r_S=\sum_{i\in S}dt_i e_i .
\]
Their total degrees are $-1,0$, respectively. For $x\in L^p$ define
\begin{equation}\label{Phi}
        \Phi(x)_S=(-w_S)^p\big(x-r_S d_Lx\big).
\end{equation}
The internal differential on $E_S\otimes L$, extended past forms
with its Koszul sign, sends $r_S$ to $1$ and $w_S$ to
$-\sum_i dt_i=0$. Thus the expression is internally closed.
It has form degree $p$ and internal degree zero and restricts
compatibly on faces. Since $r_S^2=0$ and $w_S$ is even,
\[
  [x-r_Sd_Lx,y-r_Sd_Ly]=[x,y]-r_Sd_L[x,y],\qquad
  d_\Omega\Phi(x)_S=(-w_S)^{p+1}d_Lx.
\]
This proves the bracket and differential identities.

For $0\le p\le n$ put $M_p(S)=\bigwedge^p W_S$ and
$N_p(S)=\bigwedge^p K^S$. By Lemmas~\ref{graded} and
\ref{integration}, the filtration quotient on the right is
computed by $C^\bullet(M_p)\otimes L^p$, with $L^p$ here a
coefficient space. Contraction gives exact sequences
\[
        0\longrightarrow M_p\longrightarrow N_p
        \xrightarrow{\partial} M_{p-1}\longrightarrow0
                       \qquad(1\le p\le n).
\]
For $1\le p\le n$ each exterior basis monomial on a $p$-subset $I$
contributes to $C^\bullet(N_p)$ on exactly the faces containing $I$.
Up to a shift and orientation signs this summand is the augmented
cochain complex on $U\setminus I$, with the augmentation at $I$.
It is acyclic since $p<|U|$. Starting from $M_0=K$ we obtain
\begin{equation}\label{oneclass}
 H^a C^\bullet(M_p)\cong
       \begin{cases}K & a=p,\\ 0 & a\ne p.\end{cases}\qquad(0\le p\le n)
\end{equation}
On the graded piece the map is $x\mapsto(-w_S)^p x$.
For $S=\{i_0<\cdots<i_p\}$ substitute
$dt_{i_0}=-\sum_{j>0}dt_{i_j}$. Integration in the indicated
orientation gives
\[
  (-1)^{p(p+1)/2}
   (e_{i_1}-e_{i_0})\wedge\cdots\wedge(e_{i_p}-e_{i_0})\otimes x .
\]
Moving the exterior letters past the one-forms gives
$(-1)^{p(p-1)/2}$, and the $p!$ identical terms cancel the volume
$1/p!$. For nonzero $x$ this cocycle cannot be a boundary, since
$C^{p-1}(M_p)=0$. Hence \eqref{oneclass} identifies the map on
every graded piece as a quasi-isomorphism. Finite filtration
induction concludes the proof.
\end{proof}

\section{Assembly on connective test algebras}\label{assemble}

Matching the ranks in \eqref{oneclass} would only recover linear
information. We now use the Lie map itself. We work with an
arbitrary commutative DG algebra $R$ in nonpositive cochain degrees.
There is no Artinian or nilpotence condition on $R$.

\subsection{Spaces of solutions}
For a nilpotent DG Lie algebra $M$ write $\MC_\bullet(M)$ for the
simplicial set with $q$-simplices
\[
 \{\alpha\in(\Omega_q\otimes M)^1:
                  d\alpha+\tfrac12[\alpha,\alpha]=0\},
 \qquad \Omega_q=\Omega(\{0,\ldots,q\}).
\]
We use two results. A surjective map of nilpotent DG Lie algebras
induces a Kan fibration \cite[Proposition~4.7]{Getzler}. A filtered
map inducing quasi-isomorphisms on every step of a complete
bracket-compatible filtration induces a weak equivalence on these
simplicial sets \cite[Theorem~2.2 and Remark~2.3]{DR}. Here all
filtrations terminate, with $F^1$ the whole algebra, so completion
does not change any tensor product.

The simplicial frame
\begin{equation}\label{frame}
               R_q=\tau_{\le0}(\Omega_q\otimes R)
\end{equation}
uses cycles in degree zero. It is weakly constant by contraction
of the simplex. It is Reedy fibrant because the matching maps
are surjective in negative degrees by boundary extension. Thus maps
of DG algebras from a cofibrant algebra into this frame compute the
derived mapping space \cite[Proposition~4.4]{DK}. For the finite $L$ of
Lemma~\ref{strictify} this gives
\begin{equation}\label{represent}
             \Map(\CE(L),R)\simeq\MC_\bullet(L\otimes R).
\end{equation}
Indeed the generators dual to $L^p$ take values in degree $1-p$,
and the equation for a DG map is the equation defining a simplex.
Maps from a nonpositive DG algebra automatically land in the
truncation in \eqref{frame}. For an affine space $Y$ we write
$Y(R)$ for the simplicial set of points with
$Y(R)_q=Y(Z^0(\Omega_q\otimes R))$. This computes
$\Map(\mathcal O(Y),R)$ since the coordinate ring is polynomial.

\begin{lemma}\label{descend}
There are natural pointed equivalences
\[
 \MC_\bullet(L\otimes R)
  \simeq\MC_\bullet(\TW(\h)\otimes R)
  \simeq\holim_{S\in\PU}\MC_\bullet(\h_S\otimes R).
\]
\end{lemma}
\begin{proof}
Theorem~\ref{compare} gives the first assertion by filtered
invariance, since tensoring complexes over $K$ preserves
quasi-isomorphisms. For the second put $M_S=\h_S\otimes R$ and
$A_S=\MC_\bullet(M_S)$. A model for the limit on the right is
the simplicial mapping space
$\Nat((\Delta^S)_S,(A_S)_S)$.
Indeed the simplex diagram is a cofibrant replacement of the
constant point on this direct category. Its latching maps are
boundary inclusions, and the $A_S$ are Kan.

For a fixed $M=M_S$ and finite simplicial complex $Y$, compatible
forms on $Y$ give a comparison
\[
 \MC_\bullet(\Omega(Y)\otimes M)\longrightarrow
                 \Map_{\rm sSet}(Y,\MC_\bullet(M)).
\]
It uses pullback and multiplication of forms on the product with
a simplex. For $Y$ a simplex both sides evaluate equivalently at
a vertex by contraction and filtered invariance. Build any finite
$Y$ by attaching simplices. Restriction to a boundary is surjective
on forms and thus a Kan fibration after $\MC_\bullet$. On mapping
spaces it is a fibration since the target is Kan. Both sides turn
attachments into homotopy pullbacks, giving the comparison for $Y$.

Now add the faces $S$ of the indexing simplex in increasing dimension.
The preceding faces prescribe a boundary in the current coefficient
algebra $M_S$ via the inclusions. On the forms side each step pulls
back the fibration for $\Delta^S$ and its boundary with coefficients
$M_S$. On the natural-transformation side it pulls back the
corresponding mapping-space fibration. The fixed-coefficient
comparison applies to each step. Finite compatibility limits of
complexes commute with tensoring over a field, and the equations
for $\MC_\bullet$ commute with these limits. This identifies the
left side of the second comparison with the claimed space of
compatible families.
\end{proof}

\subsection{From gauge orbits to the observed cosets}

The homotopy fiber computation below keeps track of the direction
of the cosets. It also avoids any assumption that the polynomial
sections of different quotients are compatible. For $S\in\PU$ put
\[
 E'_S=\exp\big((\Omega_\bullet\otimes\h_S\otimes R)^0\big),\quad
 \Gamma_S=\exp Z^0(\Omega_\bullet\otimes\h_S\otimes R)=H_S(R),
 \quad A_S=\MC_\bullet(\h_S\otimes R).
\]
Use $E',\Gamma,A$ without subscripts for their values at $U$.
In particular $\Gamma=G(R)$.

\begin{lemma}\label{gauge}
The orbit map $E'_S\to A_S$, $u\mapsto u*0$, is a Kan fibration
with fiber $\Gamma_S$, and $E'_S$ is contractible. There is a
natural equivalence of diagrams
\begin{equation}\label{pull}
       P_S=E'\times_A A_S \xrightarrow{\ \sim\ } (G/H_S)(R).
\end{equation}
\end{lemma}
\begin{proof}
In exponential coordinates the simplicial group $E'_S$ admits
fillers for all boundaries by extension of degree-zero forms with
coefficients. This proves contractibility. The gauge action is
\[
 (\exp u)*\alpha
     =e^{\ad u}\alpha-
         \left(\sum_{j\ge0}\frac{(\ad u)^j}{(j+1)!}\right)du.
\]
All series are finite. This formula follows by conjugating the
differential plus $\alpha$, or by adjoining a degree-one symbol
$\partial$ with $[\partial,x]=dx$, $[\partial,\partial]=0$ and
conjugating $\partial+\alpha$. Its stabilizer at zero is $\Gamma_S$
because the operator on $du$ is invertible. In every simplicial
degree $H^1(\Omega_q\otimes R)=0$. Reduce a solution modulo successive
central layers of $\h_S$. After a gauge transformation makes the
image zero in a quotient, the remaining solution in the next layer
is a closed degree-one element. A primitive supplies a gauge
transformation killing that layer. Induction proves transitivity.

A degreewise surjective orbit projection with free transitive
simplicial group action on the fibers is a Kan fibration. Lift a
simplex arbitrarily and adjust its prescribed horn by filling the
resulting horn in the acting simplicial group. Applied to the right
action of $\Gamma_S$ this proves the first claim.

Identify $P_S$ with the elements $e\in E'$ taking zero into $A_S$.
Write $e=u g$ with $u\in E'_S$, $g\in\Gamma$ by choosing $u$ with
$u*0=e*0$. Send $e$ to $g^{-1}\Gamma_S$. Changing the choice of
$u$ does not change this coset. The map is natural under inclusions
of the $S$ and in $R$. Its fibers are free transitive left
$E'_S$-orbits, so it is a fibration with contractible fibers.
Finally $\Gamma/\Gamma_S=(G/H_S)(R)$, since the polynomial
trivialization in Proposition~\ref{actual} gives this identity
degreewise over the rings of cycles. This proves \eqref{pull}.
\end{proof}

\subsection{The two structure maps}
\begin{proof}[Completion of the proof of Theorem A]
Take all proper subsets of $U$ and adjoin the empty test as in
\eqref{glue}. Complementation $J\mapsto S=U\setminus J$ reverses
arrows. Proposition~\ref{actual} and Lemma~\ref{gauge} give
\[
    \Map(\C_\Delta,R)\simeq\holim_{S\in\PU}(G/H_S)(R)
                               \simeq\holim_{S\in\PU}P_S .
\]
We spell out the splitting on simplicial sets. Put $W'_S=\Delta^S$
and write $T=\Nat(W',A_\bullet)$ for the simplicial set of
compatible maps, with $A_\bullet$ denoting the diagram
$S\mapsto A_S$. A compatible map from $W'$ to a constant diagram
is determined by its value on $\Delta^U$. Thus
\[
 \Nat(W',P)=
 \Map_{\rm sSet}(\Delta^U,E')
 \times_{\Map_{\rm sSet}(\Delta^U,A)}T .
\]
As in Lemma~\ref{descend}, this computes $\holim_S P_S$. Fix a
vertex $i$. Evaluation at $i$ makes the composite
$T\to\Map_{\rm sSet}(\Delta^U,A)\to A$ strictly zero, since
$A_{\{i\}}=*$. The evaluation square gives a trivial Kan fibration
\[
 \Map_{\rm sSet}(\Delta^U,E')\longrightarrow
       \Map_{\rm sSet}(\Delta^U,A)\times_A E' .
\]
Indeed $\{i\}\to\Delta^U$ is a trivial cofibration and $E'\to A$
is a Kan fibration. Pulling back along $T\times\Gamma$ gives a
natural weak equivalence $\Nat(W',P)\to T\times\Gamma$. After
inversion on $\Gamma$ and interchange of the factors, we obtain
\[
 \Map(\C_\Delta,R)\simeq G(R)\times\Map(\CE(L),R)
\]
by Lemma~\ref{descend} and \eqref{represent}.

By \eqref{pull}, the first projection is evaluation on the test
$U\setminus\{i\}$, giving the section from that test. The cosets
of a source point $g$ lift to the constant family $g^{-1}$ over
the zero solutions. Thus the source map is $g\mapsto(g,0)$.
The comparisons are natural in every connective $R$. Yoneda and
Lemma~\ref{strictify} give \eqref{split} with both structure maps.
In particular $H_0(\epsilon)$ is the identity under this
identification, and the fiber is $D$. The bounds in
Section~\ref{bounds} are attained since $|U|=n+1$ and $k=n$.
The degree estimate follows from Corollary~\ref{dimensions}.
\end{proof}

For a target with one generator of degree $m$ and zero differential,
only $L^{m+1}$ is nonzero. All proper $\h_S$ vanish and $\g$ is a
line. The construction reduces to repeated observation of the
same parameter on the simplex boundary, extending the opening
example to every degree.

\section{Quadratic observations and long differentials}\label{length}

Return to homological grading on algebras. A positive semifree
algebra is \emph{two-stage} if its generators are $X\oplus Y$
with $dX=0$ and $dY\subseteq\Sym X$. The differential on $Y$
may have a linear part. All maps and retracts here are augmented.
For the two-stage convention in rational homotopy theory see
\cite[Section~1]{JL}. Examples separating two and three stages
appear in \cite[Appendix~A]{Amann}. We will rule out even a
homotopy retraction and keep track of the polynomial degree needed
to realize the example.

\subsection{An obstruction to a two-stage retract}

For a minimal algebra $A$ write $J=\ker(A\to K)$ and
$Z_+=J\cap\ker d$. Write $Z_+^2$ for the linear span of products
of two positive cycles. Define the linear map
\begin{equation}\label{two}
 \theta_j:(J/J^2)_j\longrightarrow
    A_{j-1}\big/\big(d((J^2)_j)+(Z_+^2)_{j-1}\big),
             \qquad [z]\longmapsto[dz].
\end{equation}
This is well defined since a change by a decomposable contributes
to the first denominator summand.

\begin{lemma}\label{obstruction}
If $A$ is a homotopy retract of a positive two-stage semifree
algebra, every $\theta_j$ vanishes.
\end{lemma}
\begin{proof}
Let $T=\Sym(X\oplus Y)$ be such an algebra with its two-stage
differential. Represent the retraction by a DG map $g:T\to A$,
using cofibrancy. It induces a surjection on the homology of the
cotangent fibers, since the composite of the two maps of the
retract is the identity in the homotopy category. Now $Q(T)$
is represented by $X\oplus Y$ with the linear differential $d_1$.
For a class $[z]\in(J/J^2)_j$ choose a linear $t\in(X\oplus Y)_j$
with $d_1t=0$ mapping to that class. Then $dt\in(X)^2\subseteq\Sym X$.
Consequently $g(dt)\in Z_+^2$ and $z-g(t)\in J^2$, as required.
\end{proof}

For a minimal algebra with nonzero differential, its first nonzero
word length is the largest $r$ such that $dJ\subseteq J^r$.
This invariant does not depend on a choice of minimal presentation.
An equivalence of minimal positive algebras can be represented by a
DG map inducing an isomorphism on indecomposables by Lemma~\ref{minimal}.
Its linear inverse extends recursively in degree to an algebra inverse,
since decomposables involve only lower degrees. The inverse commutes
with the differential and preserves augmentation ideals.

\subsection{A family with an essential third stage}

Fix $r\ge3$, set $s=r-1$ and take closed generators
$a,b_1,\ldots,b_s,c_1,\ldots,c_s$ of degree one. Write
$b=b_1\cdots b_s$, $c=c_1\cdots c_s$. Add $p,q$ of degree $r+1$
and $z$ of degree $2r+1$ with
\begin{equation}\label{long}
       dp=ab,\qquad dq=ac,\qquad
       dz=cp-(-1)^s bq .
\end{equation}
Call the resulting free graded-commutative algebra with differential
$A_r$. The signs give $d(cp)=(-1)^sabc$ and $d(bq)=abc$.
Thus $d^2=0$. Every nonzero generator differential has length $r$.

The common factor $a$ gives a familiar relation. Before adjoining
$z$, the cycle on the right of the last equation represents a
value of the triple Massey product
$\langle[b],[a],[c]\rangle$. In the convention of
\cite[Section~5.1]{FL}, with cochain degrees the negatives of our
degrees, the two primitives in the defining system are $p$ and
$-q$. Adjoining $z$ kills that value. The obstruction below uses
the differential itself modulo the subspace in \eqref{two}.

\begin{proposition}\label{essential}
The map $\theta_{2r+1}$ for $A_r$ has rank one. Its target
has dimension two.
\end{proposition}
\begin{proof}
In degree $2r$ there are only terms $up$ and $vq$ with exterior
coefficients of degree $r-1$. There are only $2r-1$ exterior
letters, and two occurrences of $p,q$ would require degree at
least $2r+2$. The differential of a decomposable of degree $2r+1$
is zero, since it would use $2r$ exterior letters.

A positive cycle of degree at most $2r-1$ has part involving
$p,q$ of the form $up+vq$ with coefficients of degree at most
$r-2$. No nonzero monomial of $uab$ can equal one of $vac$,
since such a monomial would require all $2r-1$ exterior letters.
Hence $uab=vac=0$. Each monomial of $u$ contains a letter of
$ab$, and each monomial of $v$ one of $ac$. Products of positive
cycles in degree $2r$ therefore have zero coefficients at $cp,bq$.
Conversely every basis monomial $up$ other than $cp$ is divisible
by $\ell p$ for a letter $\ell$ in $ab$. This is a cycle and the
remaining factor is closed of degree $r-2>0$. The same holds for
the terms with $q$. Thus $cp,bq$ form a basis of the quotient in
\eqref{two}, and $dz$ gives a nonzero class.
\end{proof}

\subsection{A lower bound on polynomial degree}

\begin{lemma}\label{affine}
If all observations on an affine space are affine linear in common
coordinates, the fiber of any smooth split realization has a free
graded-commutative model with zero differential.
\end{lemma}
\begin{proof}
Translate the chosen point to the origin and subtract constants
from the observations. Write $B=\Sym V$ with $V$ the linear forms.
Each $B_J$ is $\Sym V_J$ for a subspace $V_J\subseteq V$.
The derived free algebra functor preserves homotopy colimits, so
\[
 \C_\Delta\simeq\Sym F,\qquad
 F=\hocolim_{J\ne\varnothing}V_J.
\]
The comparison is induced by $F\to V$. Since $H_0(\epsilon)$ is
an isomorphism, taking indecomposables at zero gives
$H_0(F)\cong V$. Choose cycle representatives splitting this map
and representing the positive homology of $F$. They induce an
equivalence $B\otimes\Sym H_{>0}(F)\simeq\C_\Delta$ over $B$.
The resulting section and the specified one are homotopic, since
maps out of $\Sym V$ up to homotopy are determined by their values
on $V$ in degree-zero homology. This holds over $B$ as well since
$\Map(B,B)$ is discrete. Base change to the origin gives the claim.
\end{proof}

\subsection{One coordinate system for all quadratic observations}

\begin{lemma}\label{quadchart}
Suppose the strict DG Lie model used in Section~\ref{geometry}
splits as a semidirect product $L=L_A\rtimes L_T$, where $L_A$
is an abelian DG ideal and $[L_T,L_T]$ is central in $L$. Then all
observations in \eqref{observations} can be taken of degree at most
two without changing the dimension of the source or any block.
\end{lemma}
\begin{proof}
Taking total degree-zero cycles gives
$\g=\mathfrak a\rtimes\mathfrak t$, where
$\mathfrak a=Z^0(E_U\otimes L_A)$ and
$\mathfrak t=Z^0(E_U\otimes L_T)$. The same abelian and central
bracket conditions hold. Use the common polynomial coordinates
\[
 (x,y)\longmapsto g=\exp(x)\exp(y),\qquad
       x\in\mathfrak a,\quad y\in\mathfrak t .
\]
The inverse first projects to $\exp\mathfrak t$ and then removes
that factor by right multiplication.

For each $i$ choose $j\ne i$. Sending $e_i$ to $e_j$ and fixing
all other generators gives a DG algebra retraction $E_U\to E_{S_i}$
because both generators have differential one. The induced
retraction $\rho_i:\g\to\h_{S_i}$ preserves the splitting. Its
kernel $N_i$ is an abelian ideal because the coefficient ideal
$(e_i-e_j)E_U$ has square zero. Use the same symbol for the group
retraction. Every $g$ factors uniquely as
$(g\rho_i(g)^{-1})\rho_i(g)$, so
$\log(g\rho_i(g)^{-1})\in N_i$ gives polynomial coordinates on
the coset space, with inverse $u\mapsto\exp(u)H_{S_i}$.

Write $\rho=\rho_i$ and $P=1-\rho$ on the Lie algebra. Since
$[\mathfrak t,\mathfrak t]$ is central in $\g$,
\[
        \exp(y)\exp(-\rho y)=\exp(w),\qquad
        w=Py-\tfrac12[y,\rho y]\in N_i.
\]
Now $\mathfrak a$ is abelian, so
\[
 g\rho_i(g)^{-1}
   =\exp(x)\exp(w)\exp(-x)\exp(Px)
   =\exp\big(w+[x,w]\big)\exp(Px).
\]
Here $[x,[x,w]]=0$ because $[x,w]\in\mathfrak a$.
Centrality gives $[x,w]=[x,Py]$. The final exponents belong
to $N_i$ and commute. Thus the block
has the explicit formula
\begin{equation}\label{qchart}
       q_i(x,y)=P(x+y)-\tfrac12[y,\rho y]+[x,Py].
\end{equation}
All terms have degree at most two. Reparametrizing each quotient
preserves its image ring, and the change of source coordinates is
common to the whole diagram.
\end{proof}

\subsection{Realizing the family}
\begin{proof}[Proof of Theorem C]
The obstruction follows from Lemma~\ref{obstruction} and
Proposition~\ref{essential}. Theorem~A gives the minima
$2r+2$ and $2r+3$. To control polynomial degree independently
of $r$, put $B_1=b_1$, $C_1=c_1$. For $2\le j\le s$ adjoin
closed $B_j,C_j$ of degree $j$ and generators $P_j,Q_j$ of
degree $j+1$ with
\[
        dP_j=B_j-B_{j-1}b_j,\qquad dQ_j=C_j-C_{j-1}c_j .
\]
Keep the original degree-one generators and replace \eqref{long} by
\[
        dp=aB_s,\qquad dq=aC_s,\qquad dz=C_s p-(-1)^sB_s q .
\]
The previous sign calculation applies. Map $B_j,C_j$ to the
corresponding prefix products, $P_j,Q_j$ to zero, and the original
generators to themselves. Before adding $p,q,z$ this is a
quasi-isomorphism. The triangular change from $B_j,C_j$ to
$dP_j,dQ_j$ displays contractible pairs. In either parity the
free algebra on a contractible pair is equivalent to $K$ in
characteristic zero. After adding $p,q$ and then $z$, filter by
the number of newly added generators at each step. The associated
graded preserves the comparison and each filtration is finite
degreewise.

The new differential has only linear and quadratic terms.
Shifted duality makes it the coordinate algebra of a strict DG Lie
algebra. The linear, quadratic and cubic parts of $d^2=0$ give,
respectively, the square-zero, derivation and Jacobi identities.
Its highest Lie degree is $2r+2$. Split the Lie algebra by
taking $L_A$ to be the span of the shifted duals of $a,p,q,z$
and $L_T$ the span of all remaining shifted duals. The linear
terms preserve this splitting. Every quadratic term involving
one of $a,p,q,z$ has exactly one such input and occurs in the
differential of $p,q$ or $z$. Thus $L_A$ is an abelian ideal.
The only brackets within $L_T$ take values in the shifted duals
of $P_j,Q_j$, which are central because these generators occur in
no quadratic input. Lemma~\ref{quadchart} gives the upper bound.

Conversely, Lemma~\ref{affine} and the uniqueness of minimal
presentations proved above exclude affine-linear observations
since $dp\ne0$ in $A_r$. Hence the minimum polynomial degree is
two, attained in the same construction as both counting minima.
\end{proof}

To see where a cubic term could enter, give the shifted duals of
$a,b_i,c_i,B_j,C_j$ weight one, those of $P_j,Q_j,p,q$ weight two
and that of $z$ weight three. Brackets add weights, so this family
has nilpotency class at most three. For the single exponential
$g=\exp(\xi)$ put $h=\rho_i\xi$ and $u=\xi-h$. The
Baker--Campbell--Hausdorff formula gives
\[
 \log\big(\exp(\xi)\exp(-h)\big)
     =u+\tfrac12[h,u]+\tfrac16[h,[h,u]] .
\]
Indeed $[u,[h,u]]=0$ since $N_i$ is abelian. The split source
coordinates of \eqref{qchart} remove the need to retain the
double bracket in the observation polynomials.

For $r=3$, the nonzero Lie dimensions of this strict model are
$5,2,2,2,1$ in degrees $2,3,4,5,8$. Formula~\eqref{dims} gives
source dimension $505$ and block dimension $218$.
Thus eight-block tests on nine observations already allow a target
with vanishing quadratic differential that is not a two-stage
retract. In this family the degree stays at two while the number
of blocks and their dimensions grow. The splitting in
Lemma~\ref{quadchart} is an additional hypothesis on the strict
model. The general degree bound of Theorem~A uses only the grading.

\clearpage

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}